\documentclass[11pt]{article}
\usepackage[T1]{fontenc}\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
\input{glyphtounicode}\pdfgentounicode=1
\fi
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,microtype,booktabs}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Uniform transition between simultaneous and sequential Jordan-block mergers under the Aluthge transform},pdfauthor={Robert Barritz},pdfsubject={Uniform three-block Aluthge transition;Preprint Version 1;candidate results}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{plain}

\allowdisplaybreaks[2]\emergencystretch=2em
\PaperTitle{Uniform transition between simultaneous and sequential Jordan-block mergers under the Aluthge transform}\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}\PaperEditionDate{30 October 2026}
\begin{document}\PaperTitleBlock
\begin{abstract}
Three fixed Jordan blocks are joined by two positive weak links whose power
exponents approach balance. We obtain a calibrated reference approximation for
ordinary half Aluthge iteration that is uniform over every observation time
above any diverging lower bound and over any shrinking exponent gap. The
scaled gap $d\log(1/\varepsilon)$ selects a coupled simultaneous profile or one
of two separated merger limits. At either separated endpoint the first merger
changes the background of the remaining link, and an exact weighted product
determines its late entrance amplitude. The proof retains independent weak-entry
estimates through the first merger, uses a duration-independent whole-cut
estimate between mergers, and controls the final tail by full triangular
stability. The matrix approximation is in a specified moving triangular gauge;
the squared-norm consequence is unitary invariant. Block sizes and positive
coefficients are fixed. No quantitative error rate is claimed.
\end{abstract}
\PaperAssuranceStatus{Theorem~\ref{thm:main} and its stated consequences are
candidate results under AIM-R v2.6 Accepted~\cite{AIMR}. The established-status
threshold has not been met. The analytical argument uses the explicitly stated
supporting candidate results of the companion papers. Claude (Anthropic) provided adversarial AI reviews and fresh-context exposition
assessments of Draft 1. The support records their scopes, accepted dependencies
and the corrections carried into this revision; AI review does not establish the result.}
\section{Introduction}\label{sec:intro}
The iterated Aluthge transform of a fixed matrix converges to a normal matrix
\cite{APS}. A different question arises near a matrix with several Jordan
blocks: how does a small joining entry change the time at which the iteration
begins to resemble one larger block? With two weak links, the first merger
also changes the background seen by the second.

For three fixed blocks, earlier candidate results give calibrated limits when the two initial
crossover exponents have a fixed strict ordering \cite{Separated}, and when
they are exactly equal \cite{Balanced}. Those statements do not assert
uniformity as the ordering gap tends to zero. In particular, substituting a
small positive gap into a fixed-gap theorem does not justify a limit along a
gap that itself depends on the weak-link parameter. On the $d>0$ side,
the fixed-gap argument uses the residual size $h=\varepsilon^d$ and
gap-dependent restart thresholds; it explicitly disclaims uniformity as the
gap vanishes \cite[Lemma 5.1]{Separated}. An additive background error
therefore need not be small relative to the remaining link.

This paper gives one reference curve for the whole transition. If the left
power differs from its balanced value by $d$, the relevant parameter is
$s=d\log(1/\varepsilon)$. Bounded $s$ retains a coupled simultaneous profile.
When $s$ tends to either infinity, the same family resolves into an early
merger, an intermediate core and a calibrated late merger. The main theorem
is uniform over every observation time above any diverging lower bound; it
does not require a fixed crossover window.

After a fixed discrete burn-in, a cubic matrix flow is rescaled by
$\tau=\log(t+1)$. This places the reference on the logarithmic iteration
clock $\log m$. The exact weighted cut product, its full-triangular drift
identity and fixed-prefix relative normalization come from
\cite[Lemmas 4.1--4.2]{Separated}. They supply a relative positive
normalization even when the remaining link is smaller than an uncontrolled
additive error. The product-calibrated plateau passage and cubic reversal
also come from \cite[Corollary 6.2 and Section 7.4]{Separated}. We repeat
these arguments where needed, making their independent-entry or sequential
form explicit. The whole-cut bound of \cite[Lemma 5.1]{Separated} is stated
at a fixed ordering gap; here the gap-free independent-entry estimates of
\cite[Lemma 3.1]{Balanced} extend it to arbitrary two-scale sequences.

Relative to those companion results, the contribution is the uniform
transition and its calibrated synthesis. We prove two-scale passage with no
relation between the small scales, identify both endpoints of the coupled
reference family and exhaust all observation-time sequences, including an
arbitrarily long intermediate wait and the final tail. A global Lipschitz
bound in the shape parameter is derived from the existing logarithmic
contraction; we also give a shorter proof of the restricted two-block strong
uniqueness needed here. The final discrete comparison fixes the burn-in
before any parameter limit.

The one-link constants, isolated-block profiles, spectral calculations and
discrete/cubic comparison are imported from \cite{OneLink,Separated}; the
coupled reference, logarithmic contraction and graded ancient selection are
imported from \cite{Balanced}. The product machinery and cubic reversal
just listed are imported from \cite{Separated}, rather than new identities
or a new passage principle. The new use of their stated hypotheses supplies
the no-rate-relation extension and the all-time conclusion.
General nilpotent-flow geometry
\cite{SV} and the continuous Aluthge-related flows of \cite{Izumi} provide
related background. Izumi's compact-time approximation with a shrinking
transform parameter is distinct from the fixed-half iteration studied here.
The inverse-transform results of \cite{AL} concern a different iteration.
No new general theory of matrix flows or Lotka--Volterra stability is claimed.

The intended reader is a specialist familiar with finite-dimensional operator
theory, elementary matrix ODEs and local spectral estimates. Section~\ref{sec:setup}
states the uniform result. Section~\ref{sec:inputs} collects the precise
analytical inputs and develops reference and product controls.
Section~\ref{sec:matching} proves the separated limits with no relation
between their two small scales. Section~\ref{sec:uniform} assembles the
all-time proof, and Section~\ref{sec:example} works an unequal-block example
and the necessary lower-time restriction.

\section{Setup and the uniform limit}\label{sec:setup}
Fix integers $p,q,r\geq1$ and real $a,b,\beta>0$. Put
\begin{equation*}
n=p+q+r,\quad \gamma_1=(p+q)/4,\quad \gamma_2=(q+r)/4,
 \quad \gamma=n/4,\quad
 \alpha_0=\beta\gamma_1/\gamma_2,\quad \kappa_0=\beta/\gamma_2.
\end{equation*}
For $0<\varepsilon<1$ and real $d$ near zero, define
\begin{equation}
\begin{aligned}L&=\log(1/\varepsilon),&T&=\kappa_0L,&s&=dL,\\
\delta_1&=a e^{-\gamma_1T-s},&&\delta_2=b e^{-\gamma_2T}.\end{aligned}
\label{eq:p1_1}
\end{equation}
Thus $\delta_1=a\varepsilon^{\alpha_0+d}$ and
$\delta_2=b\varepsilon^\beta$. Let
\begin{equation*}
A_0=I+N_0,\qquad
 N_0=J_p\oplus J_q\oplus J_r+\delta_1E_{p,p+1}
                    +\delta_2E_{p+q,p+q+1},
\end{equation*}
where $J_k$ has all first superdiagonal links equal to one. The positive-diagonal
triangular gauge is
\begin{equation}
R_m^\top R_m=|A_m|,\qquad A_{m+1}=R_mA_mR_m^{-1},\qquad A_m=I+N_m.
\label{eq:p1_2}
\end{equation}
Here $|A|=(A^\top A)^{1/2}$. For the polar decomposition $A=U|A|$,
the ordinary half Aluthge transform is
$\Delta(A)=|A|^{1/2}U|A|^{1/2}$; the triangular update above is
unitarily equivalent to its iteration. All matrix norms below are Frobenius
norms, $[B,D]=BD-DB$, and $E_{ij}$ is the matrix unit. Write
\begin{equation*}
C(Z)=Z^\top Z-ZZ^\top,\quad
 F(Y)=\tfrac18[\operatorname{up}C(Y),Y],\quad G(Z)=Z/2+F(Z),
\end{equation*}
where $\operatorname{up}$ retains the strict upper triangle and half the
diagonal. For $k\geq1$ put
\begin{equation*}
W_k=2\sum_{i=1}^{k-1}\sqrt{i(k-i)}E_{i,i+1},\quad W_1=0,
 \qquad C_{u,v}=[2^{u+v-2}(u-1)!(v-1)!]^{-1/2}.
\end{equation*}
Let $P=W_p\oplus W_q\oplus W_r$ and
$e_1=E_{p,p+1}$, $e_2=E_{p+q,p+q+1}$. Write $\ell_i(Z)=Z_{i,i+1}$
for a first link. The positive bidiagonal ancient reference $Z_{A_1,A_2}$
solves $Z'=G(Z)$, has internal past limit $P$, and has cut entrances in the
ratio-limit sense
\[
 e^{-\gamma_1\theta}\ell_p(Z(\theta))\longrightarrow A_1,\qquad
 e^{-\gamma_2\theta}\ell_{p+q}(Z(\theta))\longrightarrow A_2
 \quad(\theta\to-\infty).
\]
Existence and uniqueness, including the graded class used below, are recalled
in Proposition~\ref{prop:inputs}(c). Set
\begin{equation}
\mathcal Z_s(\theta)=Z_{a e^{-s}C_{p,q},\,bC_{q,r}}(\theta).
\label{eq:p1_3}
\end{equation}
The one-link reference $w_{u,v;c}$ has past core $W_u\oplus W_v$ and
entrance $c e^{(u+v)\theta/4}E_{u,u+1}$ in the same ratio-limit sense.

For variations, treat $\delta_1,\delta_2$ as independent parameters. For a fixed
discrete prefix $M$, the physical cubic flow and its rescaling are
\[
 \frac{dY_M}{dt}=F(Y_M),\qquad Y_M(0;\delta_1,\delta_2)=N_M(\delta_1,\delta_2),
 \qquad Z_M(\tau;\delta_1,\delta_2)=e^{\tau/2}Y_M(e^\tau-1;\delta_1,\delta_2).
\]
Thus $Z_M'=G(Z_M)$. At this fixed $M$ put
\[
 Z_0(\tau)=Z_M(\tau;0,0),\qquad
 V_j(\tau)=\left.\partial_{\delta_j}Z_M(\tau;\delta_1,\delta_2)\right|_{(0,0)}.
\]
Here $Z_0$ is the disconnected background, not the initial matrix $N_0$.
In an adjacent-rectangle formula, the corresponding rectangular part of
$V_j$ is understood. The dependence on fixed $M$ is suppressed in $Z_0,V_j$.
These conventions also specify $Y_M$ and the variations in Proposition~\ref{prop:inputs}.

\begin{theorem}[Uniform transition]\label{thm:main} For every positive function
$\omega(\varepsilon)\to0$ and every positive integer lower bound
$m_0(\varepsilon)\to\infty$,
\begin{equation}
\sup_{|d|\leq\omega(\varepsilon)}\;\sup_{\substack{m\geq m_0(\varepsilon)\\m\in\mathbb N}}
\bigl\|\sqrt m\,N_m(\varepsilon,d)-\mathcal Z_{dL}(\log m-T)\bigr\|\longrightarrow0.
\label{eq:p1_4}
\end{equation}
Equivalently the error tends to zero along every sequence
$\varepsilon_j\to0,d_j\to0,m_j\to\infty$. No smoothness or monotonicity is
required. Eventually $\alpha_0+d>0$. The comparison curve is also exactly
$Z_{C_{p,q}\delta_1,C_{q,r}\delta_2}(\log m)$ by time-translation covariance.

\end{theorem}

The matrix assertion uses \eqref{eq:p1_2}. Its unitary-invariant consequence is the same
uniform convergence of
\begin{equation}
m\|\Delta^m(A_0)-I\|^2-\|\mathcal Z_{dL}(\log m-T)\|^2
\label{eq:p1_5}
\end{equation}
to zero for the ordinary half Aluthge transform. There is no quantitative
rate, varying dimension, complex phase, generic perturbation or extra-block
assertion. Divergence of the lower observation time cannot be dropped in general; see Section~\ref{sec:example}.

\section{Analytical inputs and calibrated reference control}\label{sec:inputs}
The following proposition states the imported results in the form used here.
Its bounded-family and independent-entry clauses are important: a fixed-orbit
convergence statement would not suffice. The accompanying support retains the
exact source arguments. Their candidate assurance is unchanged.
\begin{proposition}[Analytical inputs]\label{prop:inputs}
\begin{enumerate}[label=(\alph*)]
\item \textbf{Flow, blocks and spectrum} The full real strictly upper triangular cubic
flow is global forward, first-link positivity persists, and bounded initial
families have a common rescaled norm bound. Its physical energy satisfies
$E'=-\|C(Y)\|^2/8\leq-c_nE^2$. A positive size-$k$ block rescales to $W_k$ at
every logarithmic exponential rate below one. At $W_k$, $DG$ on the entire
real strictly upper space is self-adjoint with top at most $-1$. At a two-block
core the cross top is simple, $(u+v)/4$, with gap at least $1/2$; its top unit
vector is the joining entry. The estimates allow equality in the gap bound;
they use the gap below the top, not stability of every cross mode. See \cite[Proposition 3.1]{Separated} and \cite[Sections 3--4]{OneLink}.

\item \textbf{Independent-entry passage} Fix $M$ first. Let
$Y_M(0)=N_M(\delta_1,\delta_2)$ and
$Z_M(\tau)=e^{\tau/2}Y_M(e^\tau-1)$. Let $Z_0$ be its disconnected background,
which tends to $P$. Decompose $Z_M-Z_0$ into internal blocks $D$, adjacent
rectangles $X_1,X_2$, and outer rectangle $X_o=X_{13}$. Put
$h_j=\delta_j e^{\gamma_j\tau}$. There are constants, depending on this fixed
$M$ and dimensions but not the two small entries or interval length, such that
while $\max h_j\leq\eta$,
\begin{equation}
\begin{aligned}\|D\|&\leq H(h_1^2+h_2^2),&\|X_j\|&\leq K h_j,&\|X_o\|&\leq K_o h_1h_2,\\
\|X_j-\delta_j V_j\|&\leq K_v h_j(h_1^2+h_2^2).\end{aligned}
\label{eq:p2_1}
\end{equation}
and $e^{-\gamma_j\tau}V_j\to C_j e_j$, with
$C_1=C_{p,q},C_2=C_{q,r}$. In particular the full rectangular relative bound is
\begin{equation}
\|X_j/h_j-C_je_j\|\leq
 \|e^{-\gamma_j\tau}V_j(\tau)-C_je_j\|+K_v(h_1^2+h_2^2).
\label{eq:p2_2}
\end{equation}
The first term tends to zero at fixed $M$. No additive error independent of
$h_j$ was divided by a small link in obtaining \eqref{eq:p2_2}.

The same graded bounds hold for ancient cutoff constructions with constant
background $P$, with constants independent of the cutoff and variations
$e^{\gamma_j\tau}e_j$. Here the prototype is the constant-background family
$Z(0)=P+\delta_1e_1+\delta_2e_2$ and its ancient cutoffs.
Its first variations are $e^{\gamma_j\tau}e_j$, so the linear coefficient is one;
the factors $C_j$ are included by choosing the prescribed reference amplitudes,
not by applying the actual-prefix calibration a second time. After passage
to an ancient limit the bounds hold whenever
both incoming weights are below the threshold, irrespective of the sign of
the chosen time coordinate: apply the cutoff estimates up to that time before
sending the cutoff to the past. See \cite[Lemma 3.1 and Section 5]{Balanced} and the independent-parameter part of \cite[Section 5]{Separated}. The bootstrap
denominators are $1/2,2\gamma_1,2\gamma_2$ and
$\gamma_1+\gamma_2-(p+r)/4=q/2>0$. None is an ordering exponent gap.

\item \textbf{Ancient selection and reference orbits} Positive bidiagonal references exist,
are unique under their stated limit-only entrances, and tend forward to $W_n$.
Each bidiagonal reference belongs to the following full triangular graded
class, by \cite[Lemma 4.1]{Balanced} and the constant-background construction
in part (b). The full triangular balanced ancient class is unique when
\begin{equation}
\begin{gathered}D=O(e^{2g\theta}),\qquad X_o=O(e^{(\gamma_1+\gamma_2)\theta}),\qquad g=\min(\gamma_1,\gamma_2),\\
X_j=A_j e^{\gamma_j\theta}e_j+o(e^{\gamma_j\theta}).\end{gathered}
\label{eq:p2_3}
\end{equation}
For $Q=W_u\oplus W_v$ and the local growth rate $\Gamma=(u+v)/4$,
the constructed one-link reference has expansion
$Q+c e^{\Gamma\theta}e+O(e^{2\Gamma\theta})$, $c>0$.
See \cite[Sections 3--4]{Balanced} and the one-link reference argument
recalled in \cite[Proposition 3.1]{Separated}. Two scalar entrances without the outer
grade are not a full-triangular selection theorem.
For the two-block strong class actually needed here, we give the shorter
uniqueness proof Lemma~\ref{lem:unique} below. It replaces only that restricted use, not the
broader historical one-link uniqueness statement or the balanced graded theorem.

\item \textbf{Uniform plateau tube} At $Q=W_u\oplus W_v$, write $Z=Q+D+X$,
$\Gamma=(u+v)/4$, and let $P_\perp$ be the complementary cross projection to
the joining unit vector. There is $\delta_0>0$ independent of an initial cross
bound $H_0$ such that, for each $H_0\geq1$, fixed constants give
\begin{equation}
\begin{split}
 \|X(t)\|&\leq B h e^{\Gamma t},\\
 \|D(t)\|&\leq\|D(0)\|e^{-3t/4}+K_Dh^2e^{2\Gamma t},\\
 \|P_\perp X(t)\|&\leq K_1h e^{(\Gamma-1/2)t}+K_2h^3e^{3\Gamma t}
 \end{split}
\label{eq:p2_4}
\end{equation}
for $0\leq t\leq\Gamma^{-1}\log(\eta/h)$, if $h>0$,
$\|D(0)\|\leq\delta_0$, $\|X(0)\|\leq H_0h$ and $h$ is small. Constants
are independent of waiting duration, and no regularity of a family in $h$ is
assumed. See \cite[Lemma 6.1]{Separated}. We rederive its calibration consequence
below, following \cite[Corollary 6.2]{Separated}, to display its sequential
form and the order in which the finite product drift is retained.

\item \textbf{Uniform comparison with the discrete iteration} For the bounded initial family there are
$M_*,C$ depending on dimension and initial-energy bound, not weak links, such
that for $M\geq M_*$ and $k\geq0$,
\begin{equation}
\begin{aligned}\|N_{M+k}-Y_M(k)\|&\leq C(M+1)^{-1/2}\|Y_M(k)\|,\\
\|Y_M(k)\|^2&\leq C/(M+k+1).\end{aligned}
\label{eq:p2_5}
\end{equation}
See \cite[Section 3]{OneLink} and \cite[Proposition 3.1]{Separated}, including bounded-family
reuse, time-ordered propagation and Cholesky recovery of a near-identity ratio.
There is no inverse weak entry, nonzero minor, fixed-orbit or accumulated
conjugator constant in \eqref{eq:p2_5}. It is applied only to original iterates.
\end{enumerate}\end{proposition}
\begin{lemma}[Reference bounds and continuity]\label{lem:refcontrol}
For all real $s,t,\theta$, its squared links $v_i=\ell_i^2/4$ satisfy
$0<v_i\leq i(n-i)$, and $\|\mathcal Z_s\|\leq\|W_n\|$.
With $B_n=\|W_n\|$, the time derivative has norm at most $(B_n+B_n^3)/2$.
Moreover
\[
 \sup_{\theta\in\mathbb R}\|\mathcal Z_s(\theta)-\mathcal Z_t(\theta)\|
 \leq n^{3/2}|s-t|.
\]
\end{lemma}
\begin{proof}
For a positive bidiagonal solution let $v_i=\ell_i^2/4$, $v_0=v_n=0$. Then
\begin{equation}
\begin{gathered}v_i'=v_i\bigl(1-v_i+(v_{i-1}+v_{i+1})/2\bigr),\\
v'=\operatorname{diag}(v)(\mathbf1-\mathsf Kv),\qquad
\mathsf K=I-\tfrac12(\text{path adjacency}).\end{gathered}
\label{eq:p3_1}
\end{equation}
The vector $v_i^*=i(n-i)$ satisfies $\mathsf K v^*=\mathbf1$. The box
$0\leq v\leq v^*$ is invariant: at an upper face its outward derivative is
nonpositive, and at a zero coordinate the derivative is zero. Recall the cutoff
data $Z^{[\Lambda]}(-\Lambda)=P+\sum_j A_je^{-\gamma_j\Lambda}e_j$
from \cite[Lemma 4.1]{Balanced}. Its ancient limit is the reference by the
uniqueness in Proposition~\ref{prop:inputs}(c). Each ancient
cutoff construction of a reference starts inside this box if its cutoff is
sufficiently negative. Its internal local value $j(k-j)$ is at most the
corresponding global $i(n-i)$, and the two added cuts can be made small.
Passing to the ancient limit gives, for every $s,\theta$,
\begin{equation}
\begin{gathered}0<v_i(\theta)\leq i(n-i),\qquad\|\mathcal Z_s(\theta)\|\leq\|W_n\|,\\
\|W_n\|^2=\tfrac23n(n^2-1).\end{gathered}
\label{eq:p3_2}
\end{equation}
Since $G$ is polynomial, \eqref{eq:p3_2} also bounds the time derivative uniformly in
$s,\theta$ by a dimension-only constant. For example, with $B_n=\|W_n\|$,
$\|G(Z)\|\leq(B_n+B_n^3)/2$ on this norm ball.

For two references, $\xi=\log v-\log\widehat v$ satisfies
\begin{equation}
\frac d{d\theta}\frac12\xi^\top\mathsf K^{-1}\xi
  =-\sum_i(\log v_i-\log\widehat v_i)(v_i-\widehat v_i)\leq0.
\label{eq:p3_3}
\end{equation}
For $\mathcal Z_s,\mathcal Z_t$, the incoming vector is
$-2(s-t)e_p$; all other log ratios tend to zero in the past. Thus
$\|\xi\|_{\mathsf K^{-1}}\leq2|s-t|\sqrt{(\mathsf K^{-1})_{pp}}$.
Here $\lambda_{\max}(\mathsf K)<2$ and
$(\mathsf K^{-1})_{pp}=2p(n-p)/n$, as follows by multiplying the path Green
matrix $2\min(i,j)(n-\max(i,j))/n$ by $\mathsf K$.
On the interval between two log coordinates, the derivative of
$2e^{x/2}$ is at most $n/2$, by \eqref{eq:p3_2}. Consequently
\begin{equation}
\begin{aligned}\sup_{\theta\in\mathbb R}\|\mathcal Z_s(\theta)-\mathcal Z_t(\theta)\|
&\leq n\sqrt{\lambda_{\max}(\mathsf K)(\mathsf K^{-1})_{pp}}\,|s-t|\\
&\leq n^{3/2}|s-t|.\end{aligned}
\label{eq:p3_4}
\end{equation}
This proves uniform reference continuity, including over the full time axis.
It is not a rate in \eqref{eq:p1_4}. Time translation multiplies the two incoming
amplitudes by $e^{\gamma_1t},e^{\gamma_2t}$, respectively, by uniqueness.
\end{proof}
For a cut $u\mid v$ with positive first links, define
\begin{equation}
\Phi_{u,v}(Z)=\ell_u
   \prod_{i=1}^{u-1}\ell_i^{i/u}
   \prod_{j=1}^{v-1}\ell_{u+j}^{(v-j)/v}.
\label{eq:p4_1}
\end{equation}
\begin{lemma}[Cut product and prefix calibration]\label{lem:cut}
Along a full triangular cubic solution, with whole cut $X$ and
$\Gamma=(u+v)/4$,
\[
 (\log\Phi_{u,v})'=\Gamma-\frac{u+v}{16uv}\|X\|^2.
\]
At each fixed discrete prefix $M$, jointly as the two positive entries vanish,
\[
 \frac{\Phi_{p,q+r}(N_M)}{\delta_1\delta_2^{r/(q+r)}}\to1,\qquad
 \frac{\Phi_{p+q,r}(N_M)}{\delta_2\delta_1^{p/(p+q)}}\to1.
\]
The reference incoming product is
$\lim_{\theta\to-\infty}e^{-\gamma\theta}\Phi_{p,q+r}(\mathcal Z_s(\theta))
=a e^{-s}b^{r/(q+r)}$, with its finite-time drift given by \eqref{eq:p4_5}.
\end{lemma}
\begin{proof}
We recall \cite[Lemmas 4.1--4.2]{Separated}, repeating the argument with
independent positive entries; the joint limit uses the same continuity proof.
Its total degree is $(u+v)/2$. For a full triangular cubic solution, not just
a bidiagonal one, the first-link equation is
$\ell_i'/\ell_i=1/2+(C_{ii}-C_{i+1,i+1})/16$.
The weighted differences telescope to
$\operatorname{tr}C_{11}/u-\operatorname{tr}C_{22}/v$. Writing the whole cut
as $X$, these two traces are $-\|X\|^2$ and $\|X\|^2$. Hence
\begin{equation}
\frac d{d\tau}\log\Phi_{u,v}(Z)
 =\Gamma-\frac{u+v}{16uv}\|X\|^2,\qquad\Gamma=(u+v)/4.
\label{eq:p4_2}
\end{equation}
All entries of the original outer rectangle $X_{13}$ at a merged cut are included in $X$.

Under a discrete conjugator $R$, first links multiply by $R_{ii}/R_{i+1,i+1}$.
Thus the product multiplier is
$\det(R_{11})^{1/u}\det(R_{22})^{-1/v}$.
Since $A$ is upper unipotent, $\det R=1$, and $R^\top R=|A|$ gives the
equivalent multiplier $\det(|A|_{11})^{(u+v)/(2uv)}$. This positive factor
extends continuously to disconnected parameters. At $(\delta_1,\delta_2)=0$
it equals one. At each fixed finite prefix, multiplication of finitely many
such factors therefore proves the joint relative limits
\begin{equation}
\frac{\Phi_{p,q+r}(N_M)}{\delta_1\delta_2^{r/(q+r)}}\to1,\qquad
\frac{\Phi_{p+q,r}(N_M)}{\delta_2\delta_1^{p/(p+q)}}\to1.
\label{eq:p4_3}
\end{equation}
There is no additive approximation to a vanishing product here. Empty products
are one; the telescoping also holds for singleton blocks.

For later reference, put $k=q+r$ and $\mathcal B_j=2^{j-1}(j-1)!$.
The non-cut internal factor of $\Phi_{p,k}$ at the three-block core is
\begin{equation*}
R_P=\mathcal B_p^{1/2}\mathcal B_q^{1-q/(2k)}\mathcal B_r^{r/(2k)}.
\end{equation*}
To check this, pair symmetric links of each $W_j$; an affine exponent has the
same weighted product as its average exponent. Since
$C_{p,q}=(\mathcal B_p\mathcal B_q)^{-1/2}$ and
$C_{q,r}=(\mathcal B_q\mathcal B_r)^{-1/2}$, exactly
\begin{equation}
R_P C_{p,q}C_{q,r}^{r/k}=1,\qquad\gamma_1+(r/k)\gamma_2=\gamma.
\label{eq:p4_4}
\end{equation}
It follows for $h=e^{-s}$ that
\begin{equation}
\begin{aligned}\Phi_{p,k}(\mathcal Z_s(\theta))e^{-\gamma\theta}
=a h b^{r/k}\exp\!\left[-\frac{n}{16pk}\int_{-\infty}^{\theta}\|X(v)\|^2\,dv\right].\end{aligned}
\label{eq:p4_5}
\end{equation}
The integral converges in the past by \eqref{eq:p2_1} for the constant background, and
the incoming factor is \eqref{eq:p4_4}. At $W_u\oplus W_v$ the non-cut internal product
is $C_{u,v}^{-1}$. These identities fix the absolute late entrance, not merely
its scale exponent.
\end{proof}
\begin{lemma}[Strong ancient uniqueness at a two-block core]\label{lem:unique}
At a two-block core $Q=W_u\oplus W_v$, put $\Gamma=(u+v)/4$.
Two full triangular ancient solutions with the same expansion
$Q+c e^{\Gamma\sigma}e+O(e^{2\Gamma\sigma})$ are equal.
\end{lemma}
\begin{proof}
$L_Q=DG(Q)$ is self-adjoint on the invariant internal/cross decomposition and
has full top $\Gamma$. Fix a negative half-line on which the two displacements
are bounded by a common fixed multiple of $e^{\Gamma\sigma}$. Their
difference $\mathfrak d$ is $O(e^{2\Gamma\sigma})$, and Taylor's formula gives
\begin{equation*}
\mathfrak d'=L_Q\mathfrak d+\mathcal E(\sigma),\qquad
 \|\mathcal E(\sigma)\|\leq K e^{\Gamma\sigma}\|\mathfrak d(\sigma)\|,
\end{equation*}
with $K$ fixed also on all shorter negative half-lines. The homogeneous term
from a past cutoff tends to zero, since
$\|e^{L_Q(\sigma-t)}\mathfrak d(t)\|\leq K'e^{\Gamma\sigma+\Gamma t}\to0$.
For $H_S=\sup_{\sigma\leq-S}e^{-2\Gamma\sigma}\|\mathfrak d(\sigma)\|<\infty$,
variation from minus infinity yields
\begin{equation*}
e^{-2\Gamma\sigma}\|\mathfrak d(\sigma)\|
 \leq \frac{K}{2\Gamma}e^{\Gamma\sigma}H_S,
 \qquad H_S\leq\frac{K}{2\Gamma}e^{-\Gamma S}H_S.
\end{equation*}
Choose $S$ large; then $H_S=0$. Ordinary uniqueness extends equality to the
common domain. This proof uses the full top at a merged two-block core. It is
not substituted for graded uniqueness at the original three-block core, where
the outer top can exceed either adjacent top.
\end{proof}
\begin{lemma}[Product-calibrated plateau passage]\label{lem:plateau}
Suppose a sequence of full triangular flows has initial data as in Proposition~\ref{prop:inputs}(d), with
$h\to0^+$, positive first links, and $\Phi_{u,v}(Z(0))/h\to f\in(0,\infty)$.
Then, writing $t_h=\Gamma^{-1}\log(1/h)$,
\begin{equation}
Z(t_h+\sigma)\longrightarrow w_{u,v;fC_{u,v}}(\sigma)
\label{eq:p5_1}
\end{equation}
locally uniformly for real $\sigma$. This is a sequential assertion and needs
no one-to-one or differentiable parametrization of the initial data by $h$.
\end{lemma}
\begin{proof}
This is \cite[Corollary 6.2]{Separated}, reproved here in sequential form.
In particular, the retained finite drift below is part of that argument.
Compactness and \eqref{eq:p2_4}, on fixed sufficiently negative shifted intervals,
give ancient limits with
$D=O(e^{2\Gamma\sigma})$, $X=O(e^{\Gamma\sigma})$ and
$P_\perp X=O(e^{3\Gamma\sigma})$. The homogeneous terms disappear with
factors $h^{(3/4)/\Gamma}$ and $h^{(1/2)/\Gamma}$, respectively.
In the top coordinate, $z'=\Gamma z+O(e^{3\Gamma\sigma})$, so
\begin{equation}
Z_*(\sigma)=Q+c e^{\Gamma\sigma}e+O(e^{2\Gamma\sigma})
\label{eq:p5_2}
\end{equation}
for some real $c$. The tube alone does not assert $c>0$.
By \eqref{eq:p4_2}, exactly
\begin{equation}
\begin{aligned}\Phi(Z(t_h+\sigma))e^{-\Gamma\sigma}
=\frac{\Phi(Z(0))}{h}\exp\!\left[-\frac{u+v}{16uv}\int_0^{t_h+\sigma}\|X(t)\|^2dt\right].\end{aligned}
\label{eq:p5_3}
\end{equation}
The product in \eqref{eq:p4_1} has a continuous extension to nonnegative first links,
so it can be passed to a subsequential limit before strict positivity is known.
The integral has a uniform ancient-tail bound
$B^2e^{2\Gamma\sigma_-}/(2\Gamma)$, by \eqref{eq:p2_4}. Split at the shifted
time $\sigma_-$, take the sequence limit on $[\sigma_-,\sigma]$, then let
$\sigma_-\to-\infty$. Equation \eqref{eq:p5_3} passes with the actual integral of the
limit, which is generally nonzero on a finite late window. Its right side is
positive, so the limiting cut product is positive on these ancient windows.
Only subsequently
letting $\sigma\to-\infty$ identifies its incoming product as $f$.
Using \eqref{eq:p5_2} and the internal factor $C_{u,v}^{-1}$ gives $c=fC_{u,v}>0$.
The strong-class uniqueness just proved identifies every subsequential limit
with the constructed one-link reference in Proposition~\ref{prop:inputs}(c).
Finite-time continuous dependence from a fixed ancient time extends convergence
to every compact real interval. This proves \eqref{eq:p5_1}.
\end{proof}

\section{Matching the separated limits}\label{sec:matching}
\begin{lemma}[Two-scale passage]\label{lem:twoscale}
Fix $M$. Let arbitrary sequences $T_j\to\infty$, $\eta_j\to0^+$ have weak entries
\begin{equation}
\delta_{1,j}=a \eta_j e^{-\gamma_1T_j},\qquad
 \delta_{2,j}=b e^{-\gamma_2T_j}.
\label{eq:p6_1}
\end{equation}
For the corresponding full prefix cubic flows, locally uniformly in $v$,
\begin{equation}
\begin{aligned}Z_j(T_j+v)&\to E_+(v):=W_p\oplus w_{q,r;bC_{q,r}}(v),\\
Z_j\bigl(T_j+\gamma^{-1}\log(1/\eta_j)+v\bigr)&\to w_{p,q+r;c_+}(v),\\
c_+&=a b^{r/(q+r)}C_{p,q+r}.\end{aligned}
\label{eq:p6_2}
\end{equation}
There is no condition relating the two sequences' rates.
\end{lemma}
\begin{proof}
At $T_j+v$, the weights in \eqref{eq:p2_1} are $a \eta_j e^{\gamma_1v}$ and
$b e^{\gamma_2v}$. For fixed sufficiently negative $v$, the first cut and
the outer rectangle vanish in a limit; the second has full leading matrix
$bC_{q,r}e^{\gamma_2v}e_2$ by \eqref{eq:p2_2}. Compactness on translated intervals
gives an ancient limit with zero $p\mid(q+r)$ cut. That zero cut is invariant
under $G$, so stays zero by ODE uniqueness. The spectator block has past limit
$W_p$ and displacement $O(e^{2\gamma_2v})$. Its negative internal spectrum
implies $(\|D_p\|^2)'\leq-\|D_p\|^2$ on a sufficiently negative half-line.
Integrating from $v_-\to-\infty$ forces $D_p=0$. The remaining one-link
ancient class is identified by Lemma~\ref{lem:unique} and the reference expansion in Proposition~\ref{prop:inputs}(c).
This proves the first limit in \eqref{eq:p6_2}.

The following is the no-rate-relation extension of the fixed-gap bound in
\cite[Lemma 5.1]{Separated}. Write $\mathsf X^{(j)}$ for the whole
$p\mid(q+r)$ cut of the $j$th flow, consisting of its adjacent rectangle
$X_{1,j}$ and outer rectangle $X_{o,j}$. For every fixed $S$, it satisfies
\begin{equation}
\begin{aligned}\sup_{0\leq\tau\leq T_j+S}\|\mathsf X^{(j)}(\tau)\|&\leq H_S\eta_j,\\
\int_0^{T_j+S}\|\mathsf X^{(j)}(\tau)\|^2d\tau&\leq H_S\eta_j^2.\end{aligned}
\label{eq:p6_3}
\end{equation}
To prove this uniformly, choose a fixed negative $v_0$ with
$a e^{\gamma_1v_0}\leq\eta$ and $b e^{\gamma_2v_0}\leq\eta$,
where $\eta$ is the graded threshold.
Eventually $\eta_j\leq1$, so \eqref{eq:p2_1} holds up to $T_j+v_0$. There
$\|\mathsf X^{(j)}\|^2=\|X_{1,j}\|^2+\|X_{o,j}\|^2\leq C a^2\eta_j^2e^{2\gamma_1(\tau-T_j)}$.
Integration uses only $1/(2\gamma_1)$. On the common norm ball, invariance
of the whole zero cut gives $\|G_X\|\leq K_*\|X\|$. Gronwall over the fixed
interval from $v_0$ to $S$ proves \eqref{eq:p6_3}. No long-interval Gronwall or inverse
ordering gap has entered.

Let $Q_+=W_p\oplus W_k$, $k=q+r$. Choose the internal tolerance $\delta_0$
from Proposition~\ref{prop:inputs}(d) independently of the future cross-bound constant. Then choose a fixed
$S$ such that $E_+(S)$ is within $\delta_0/2$ of $Q_+$. The first limit in
\eqref{eq:p6_2} makes the actual internal displacement at $T_j+S$ at most $\delta_0$.
Only now choose $H_0\geq\max(1,H_S)$ and Proposition~\ref{prop:inputs}(d)'s remaining constants.
By \eqref{eq:p4_2}, \eqref{eq:p4_3}, \eqref{eq:p6_3} and \eqref{eq:p4_4},
\begin{equation}
\frac{\Phi_{p,k}(Z_j(T_j+S))}{\eta_j}
   \longrightarrow a b^{r/k}e^{\gamma S}=:f_S>0.
\label{eq:p6_4}
\end{equation}
This is a relative normalization; in particular it does not divide an
uncontrolled background error by $\eta_j$. Apply Lemma~\ref{lem:plateau} at the restart.
Its local shifted coordinate is $\sigma=v-S$, so the factor $e^{\gamma S}$
in $f_S$ cancels. The resulting coefficient is $c_+$, proving the second
limit in \eqref{eq:p6_2}. The argument uses only Proposition~\ref{prop:inputs}(b)'s joint-entry constants and Proposition~\ref{prop:inputs}(d);
background convergence and $\eta_j\to0$ are separate limits with no rate relation.
\end{proof}
\begin{lemma}[Endpoints of the coupled reference family]\label{lem:refends}
As $s\to+\infty$, locally uniformly in $v$,
\begin{equation}
\mathcal Z_s(v)\to E_+(v),\qquad
\mathcal Z_s(s/\gamma+v)\to w_{p,q+r;c_+}(v).
\label{eq:p7_1}
\end{equation}
 The references also satisfy the same whole-cut plateau bounds after a fixed restart.
\end{lemma}
\begin{proof}
Apply the constant-background version of Proposition~\ref{prop:inputs}(b) to the ancient cutoff construction
with amplitudes $a hC_{p,q},bC_{q,r}$, $h=e^{-s}\leq1$. Its constants are
independent of the cutoff and $h$. Passing the bounds to the ancient limit
gives the same early identification as in Lemma~\ref{lem:twoscale}; in this case the outer
rectangle is exactly zero by bidiagonal invariance. Up to any fixed restart
$S$, the whole cut has supremum $O_S(h)$ and past integrated square
$\int_{-\infty}^S\|X\|^2=O_S(h^2)$: use the graded bound before a fixed
negative $v_0$, then a fixed-interval Gronwall bound.

Equation \eqref{eq:p4_5} consequently gives
$\Phi_{p,k}(\mathcal Z_s(S))/h\to a b^{r/k}e^{\gamma S}$.
Choose $S$ and plateau constants in the order used above and apply Lemma~\ref{lem:plateau}.
The same restart cancellation proves the late limit in \eqref{eq:p7_1}. Thus no old
face constant, lost fractional power or hidden time shift survives. This also
proves that references obey the same whole-cut plateau bounds after this fixed
restart, with constants independent of $s\to+\infty$.
\end{proof}
\begin{lemma}[The opposite ordering]\label{lem:reverse}
Let $\lambda=p/(p+q)$. If $s\to-\infty$ in the stated transition
family, the early and late clocks are $T+s/\gamma_1$ and $T+\lambda s/\gamma$.
Put $E_-(v)=w_{p,q;aC_{p,q}}(v)\oplus W_r$ and
$c_-=b a^\lambda C_{p+q,r}$. Locally uniformly in $v$, the actual prefix
cubic limits at these centers are $E_-(v)$ and $w_{p+q,r;c_-}(v)$.
The reference limits are
$\mathcal Z_s(s/\gamma_1+v)\to E_-(v)$ and
$\mathcal Z_s(\lambda s/\gamma+v)\to w_{p+q,r;c_-}(v)$.
The whole-cut plateau estimates hold between these centers.
\end{lemma}
\begin{proof}
We use the cubic reversal argument of \cite[Section 7.4]{Separated}.
Let $P_{\mathrm{rev}}$ reverse coordinate order and put
$\mathcal R(Z)=P_{\mathrm{rev}}Z^\top P_{\mathrm{rev}}$. It is an
isometry of the real strict upper space and reverses multiplication order.
Directly,
$C(\mathcal RZ)=-\mathcal R(C(Z))$ and
$\mathcal R(\operatorname{up}C)=\operatorname{up}(\mathcal R C)$ for symmetric
$C$. The two signs in the commutator cancel, giving
$G(\mathcal RZ)=\mathcal R(G(Z))$. Moreover
$\mathcal R(W_n)=W_n$, block order becomes $(r,q,p)$ and
\begin{equation}
\Phi_{r,p+q}(\mathcal RZ)=\Phi_{p+q,r}(Z).
\label{eq:p8_1}
\end{equation}

No symmetry of \eqref{eq:p1_2} is used. Apply $\mathcal R$ to the cubic flow starting
at the genuine original prefix. Its background, independent-entry parity,
graded remainders and calibrated full variations are transported isometrically;
$e_1,e_2$ and their growth rates are exchanged. Their constants are unchanged
because $C_{u,v}=C_{v,u}$. Equation \eqref{eq:p8_1} transports the already proved relative
prefix normalization. Positivity of first links is preserved. These are all
the inputs used in Lemma~\ref{lem:twoscale}, so its proof applies to this transported family,
without asserting that it is a reversed discrete prefix.

For the original parameters with $s\to-\infty$ put
\begin{equation}
\begin{gathered}T_-=T+s/\gamma_1,\qquad h_-=e^{\gamma_2s/\gamma_1},\qquad\lambda=p/(p+q),\\
T_{\ell,-}=T_-+\gamma^{-1}\log(1/h_-)=T+\lambda s/\gamma.\end{gathered}
\label{eq:p8_2}
\end{equation}
The reversed weak entries are exactly
$b h_-e^{-\gamma_2T_-},a e^{-\gamma_1T_-}$. When $d\to0$, $s=o(L)$,
so $T_-\to\infty$, while $h_-\to0$. Lemma~\ref{lem:twoscale} with reversed block data
and coefficients $b,a$ proves the negative-order limits
\begin{equation}
\begin{aligned}Z_M(T_-+v)&\to E_-(v):=w_{p,q;aC_{p,q}}(v)\oplus W_r,\\
Z_M(T_{\ell,-}+v)&\to w_{p+q,r;c_-}(v),\\
c_-&=b a^{\lambda}C_{p+q,r}.\end{aligned}
\label{eq:p8_3}
\end{equation}
For references, time translation and uniqueness give the same transported
amplitudes, so Lemma~\ref{lem:refends} proves
\begin{equation}
\begin{aligned}\mathcal Z_s(s/\gamma_1+v)&\to E_-(v),\\
\mathcal Z_s(\lambda s/\gamma+v)&\to w_{p+q,r;c_-}(v).\end{aligned}
\label{eq:p8_4}
\end{equation}
The two centers separate by
$T_{\ell,-}-T_-=-\gamma_2s/(\gamma\gamma_1)\to\infty$.
The whole-cut plateau estimates transport as well. This completes both
singular endpoints and their actual full-triangular counterparts.
\end{proof}

\section{Uniformity over all observation times}\label{sec:uniform}
\begin{lemma}[Compact-shape convergence]\label{lem:compact}
For each fixed $M$, if $T_j\to\infty$ and $s_j\to\sigma\in\mathbb R$, then
\begin{equation}
Z_{M,j}(T_j+\theta)\longrightarrow\mathcal Z_\sigma(\theta)
\label{eq:p9_1}
\end{equation}
locally uniformly.
\end{lemma}
\begin{proof}
Indeed, the weights in \eqref{eq:p2_1} become
$a e^{-s_j}e^{\gamma_1\theta}$ and $b e^{\gamma_2\theta}$; their coefficients
are bounded above and away from zero. Global bounds and the polynomial equation
give ancient subsequential limits on every fixed translated interval. Passing
the graded estimates and calibrated variations to the limit yields \eqref{eq:p2_3}
with entrances $a e^{-\sigma}C_{p,q},bC_{q,r}$. The disconnected background
tends to $P$, and the outer product grade survives. The reference
$\mathcal Z_\sigma$ belongs to the same graded class by
Proposition~\ref{prop:inputs}(c), with these exact entrances. Full ancient
uniqueness therefore compares two members of that class and identifies every limit, proving \eqref{eq:p9_1}. This argument does not start from an
unproved parameter-uniform theorem. Contradiction on compact sets of $s$, using
\eqref{eq:p3_4}, also proves compact-uniform convergence to $\mathcal Z_{s_j}$.
\end{proof}
\begin{lemma}[Final tail and intermediate plateau]\label{lem:tails}
The full triangular cubic flow has a fixed forward-invariant
contracting neighborhood of $W_n$. In either separated regime, observations
whose distance after the first center and before the second both tend to
infinity converge to the corresponding intermediate core. For the positive
order, if $s_j\to+\infty$, $\theta_j\to\infty$ and
$\theta_j-s_j/\gamma\to-\infty$, both
$Z_{M,j}(T_j+\theta_j)$ and $\mathcal Z_{s_j}(\theta_j)$ tend to
$Q_+=W_p\oplus W_{q+r}$. For the negative order the analogous limit is
$Q_-=W_{p+q}\oplus W_r$ between the two centers in \eqref{eq:p8_2}.
\end{lemma}
\begin{proof}
There is a fixed contracting neighborhood of $W_n$ for the full triangular
cubic flow. Write $Z=W_n+D$. Proposition~\ref{prop:inputs}(a) and the polynomial remainder give
\begin{equation}
(\|D\|^2)'\leq-2\|D\|^2+2K\|D\|^3\leq-\|D\|^2
\label{eq:p10_1}
\end{equation}
in a sufficiently small ball. The ball is forward invariant and
$\|D(t)\|\leq e^{-(t-t_0)/2}\|D(t_0)\|$. This is full-space continuous
trapping, not a discrete recurrence estimate or a bidiagonal restriction.

If $s_j\to+\infty$, $\theta_j\to\infty$ and
$\theta_j-s_j/\gamma\to-\infty$, then
\begin{equation}
Z_{M,j}(T_j+\theta_j)\to Q_+,\qquad\mathcal Z_{s_j}(\theta_j)\to Q_+.
\label{eq:p10_2}
\end{equation}
Fix the restart $S$ of Lemmas~\ref{lem:twoscale}--\ref{lem:refends}. At local time $t_j=\theta_j-S\to\infty$,
put $\eta_j=e^{-s_j}$. The plateau small variable is
$\eta_j e^{\gamma t_j}=e^{\gamma(\theta_j-s_j/\gamma-S)}\to0$.
Thus the observation lies inside the tube for large $j$. Both terms in the
internal bound \eqref{eq:p2_4} tend to zero, as does its whole-cut bound. This proves
\eqref{eq:p10_2} with fixed constants despite an arbitrarily long middle interval.
Reversal proves the analogous statement at $Q_-=W_{p+q}\oplus W_r$ relative
to the two centers in \eqref{eq:p8_2}.
\end{proof}
\begin{proposition}[Full-time continuous comparison]\label{prop:continuous}
For every fixed $M$ and every joint sequence
$\varepsilon_j\to0,d_j\to0,\tau_j\to\infty$,
\begin{equation}
\|Z_{M,j}(\tau_j)-\mathcal Z_{s_j}(\tau_j-T_j)\|\to0.
\label{eq:p11_1}
\end{equation}
\end{proposition}
\begin{proof}
To prove it, take an arbitrary subsequence and then extract $s_j$ convergent
in the extended real line. We show that a further subsequence has error zero
in the limit, which rules out any subsequence with error bounded below.

If $s_j\to\sigma\in\mathbb R$, put $\theta_j=\tau_j-T_j$ and extract its
extended-real limit. At a finite limit, \eqref{eq:p9_1}, \eqref{eq:p3_4} and time continuity identify
both matrices. If $\theta_j\to-\infty$, both graded weights tend to zero;
the increasing weights stay inside the small tube all the way to $\tau_j$.
The actual background tends to $P$ because $\tau_j\to\infty$, so \eqref{eq:p2_1}
gives $Z_{M,j}(\tau_j)\to P$. The constant-background reference bounds give
the same limit. If $\theta_j\to\infty$, choose a fixed $V$ with
$\mathcal Z_\sigma(V)$ in the contracting ball of \eqref{eq:p10_1}. At $T_j+V$, \eqref{eq:p9_1}
and \eqref{eq:p3_4} place both trajectories in that ball. Their subsequent elapsed time
$\theta_j-V$ tends to infinity, so both tend to $W_n$.

If $s_j\to+\infty$, the centers are $0$ and $s_j/\gamma$. Extract the
early and late relative positions. Their separation tends to infinity, leaving
exactly the following cases:

\begin{enumerate}[label=(\roman*)]
\item $\theta_j\to-\infty$. Both graded weights vanish while the actual absolute time still diverges. The graded bounds place both matrices at $P$ in the limit.
\item $\theta_j\to v\in\mathbb R$. Both matrices tend to $E_+(v)$, by \eqref{eq:p6_2}, \eqref{eq:p7_1}.
\item $\theta_j\to\infty$, $\theta_j-s_j/\gamma\to-\infty$. Both matrices tend to $Q_+$, by \eqref{eq:p10_2}.
\item $\theta_j-s_j/\gamma\to v\in\mathbb R$. Both matrices tend to $w_{p,q+r;c_+}(v)$, by \eqref{eq:p6_2}, \eqref{eq:p7_1}.
\item $\theta_j-s_j/\gamma\to\infty$. Enter the contracting ball of \eqref{eq:p10_1} at a fixed late-window coordinate. Trapping then sends both matrices to $W_n$.
\end{enumerate}

For the last row choose that coordinate using the forward endpoint of the
one-link late reference, then use local convergence before applying trapping.
No continuous-dependence estimate is run over the diverging waiting interval.

If $s_j\to-\infty$, use the early coordinate
$\theta_j-s_j/\gamma_1$ and late coordinate
$\theta_j-\lambda s_j/\gamma$. Their separation tends to infinity by \eqref{eq:p8_2}.
The same five cases use \eqref{eq:p8_3}--\eqref{eq:p8_4}, the reversed whole-cut plateau, and \eqref{eq:p10_1}.
Before the first center both graded weights vanish: they are
$a e^{\gamma_1(\theta_j-s_j/\gamma_1)}$ and
$b h_-e^{\gamma_2(\theta_j-s_j/\gamma_1)}$. The absolute early center tends
to infinity because $s_j=o(L_j)$. Every case is therefore legitimate for the
original cubic flow domain. Reversal is an isometry, so the conclusions apply
in the original gauge. This exhausts all subsequences and proves \eqref{eq:p11_1}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take any joint sequence $\varepsilon_j\to0,d_j\to0,m_j\to\infty$.
For small parameters, $\alpha_0+d_j\geq\alpha_0/2$, so both weak links
tend to zero and the initial energies have a common bound, for example
$\|N_0\|^2\leq n-1$ once both links are at most one. This gives the common
dimension/energy constants in Proposition~\ref{prop:inputs}(e); for the supremum form the same conclusion
holds uniformly over $|d|\leq\omega(\varepsilon)$.
Fix $M\geq M_*$ first, put $k_j=m_j-M$ and
$\tau_j=\log(k_j+1)\to\infty$. Equations \eqref{eq:p2_5} and \eqref{eq:p11_1} give
\begin{equation}
\limsup_j\|\sqrt{m_j}N_{m_j}
   -\mathcal Z_{s_j}(\log m_j-T_j)\|\leq C'/\sqrt{M+1}.
\label{eq:p12_1}
\end{equation}
Here $\sqrt{m_j/(k_j+1)}\to1$, the scaled cubic norms are bounded by \eqref{eq:p2_5},
and $\log(k_j+1)-\log m_j\to0$. The last clock change is harmless uniformly
in $s_j$ by the dimension-only time-derivative bound after \eqref{eq:p3_2}.
The constant $C'$ is independent of $M$, since \eqref{eq:p2_5} uses the common initial
dimension/energy bound. Only now send $M\to\infty$ in \eqref{eq:p12_1}.
This proves joint sequential convergence without choosing $M(\varepsilon)$.

If \eqref{eq:p1_4} failed for some $\omega,m_0$, choose $\varepsilon_j\to0$ and
admissible $d_j,m_j$ with error bounded below by a fixed positive number.
Then $|d_j|\leq\omega(\varepsilon_j)\to0$ and
$m_j\geq m_0(\varepsilon_j)\to\infty$, contradicting the just-proved sequential
conclusion. An integer attaining the supremum is not needed: an approximate
maximizer suffices. This proves the stated uniform quantifiers.

For completeness, the supremum form also implies the sequential form.
Given $\varepsilon_j\to0$, $d_j\to0$ and integers $m_j\to\infty$, each
positive value of $\varepsilon_j$ occurs only finitely often. On these values set
\[
 \omega(\varepsilon_j)=\max_{i:\varepsilon_i=\varepsilon_j}|d_i|+\varepsilon_j,
 \qquad m_0(\varepsilon_j)=\min_{i:\varepsilon_i=\varepsilon_j}m_i.
\]
Elsewhere set $\omega(\varepsilon)=\varepsilon$ and
$m_0(\varepsilon)=\lceil1/\varepsilon\rceil$. Finite prefixes of the sequences
are bounded away from zero in their positive $\varepsilon$ values; hence
$\omega\to0$ and $m_0\to\infty$. The supremum assertion applies to every
term of the sequence and proves the stated converse.

For \eqref{eq:p1_5}, $A_m$ is unitarily equivalent to $\Delta^m(A_0)$ by covariance
of the triangular update. The scaled norms are uniformly bounded for large
$m$ by \eqref{eq:p2_5}, and the reference bound is \eqref{eq:p3_2}. The difference of squared
norms is bounded by the matrix error times the sum of these bounded norms.
Thus \eqref{eq:p1_5} follows with exactly the same uniformity. This completes the proof
of the candidate theorem relative to Proposition~\ref{prop:inputs}(a)--Proposition~\ref{prop:inputs}(e).
\end{proof}

\section{Consequences and a worked example}\label{sec:example}
For $s\to\sigma\in\mathbb R$, at $m=\lfloor e^T x\rfloor$ the limit is
$\mathcal Z_\sigma(\log x)$ on compact positive $x$ windows. For
$s\to+\infty$ use the clocks $T$ and $T+s/\gamma$ and the reference profiles \eqref{eq:p7_1}, together with Theorem~\ref{thm:main}.
For $s\to-\infty$ use \eqref{eq:p8_2} and the reference limits \eqref{eq:p8_4}, again with the theorem. All floor errors tend to zero because
the absolute clocks diverge; \eqref{eq:p3_2} controls the reference time error uniformly.
These consequences recover the two endpoint orders even when their time-scale
separation diverges arbitrarily slowly. Positive $d$ alone is insufficient:
bounded $s$ retains a coupled profile.

\subsection{An unequal-block transition}

For $(p,q,r)=(1,1,2)$, $\gamma_1=1/2$, $\gamma_2=3/4$, $\gamma=1$ and
$\alpha_0=2\beta/3$. At the positive endpoint the clocks are $T,T+s$ and
$c_+=a b^{2/3}/\sqrt8$. At the negative endpoint they are $T+2s,T+s/2$ and
$c_-=b\sqrt a/2$. The squared core norms are $4$ initially, $16$ after a
right-first merger or $8$ after a left-first merger, and $40$ finally. This
example displays the asymmetry of the negative clock and the fractional memory.

\subsection{Why a diverging lower time is needed in general}

The diverging lower-time hypothesis cannot be dropped in general. Take $(p,q,r)=(2,1,1)$ and $m=1$.
At zero links, the nontrivial $2\times2$ block of $|I+E_{12}|$ is
$\begin{pmatrix}2&1\\1&3\end{pmatrix}/\sqrt5$; the other two coordinates are unchanged.
Its Cholesky factor has determinant one and first diagonal square $2/\sqrt5$,
so the updated link is $2/\sqrt5$. The reference at a fixed observation time
tends to the past core link $2$. The discrepancy $2-2/\sqrt5$ does not vanish.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\subsection{Scope and further directions}
All block sizes and the positive coefficients $a,b,\beta$ are fixed. Only
$\varepsilon$, the gap $d$ and the observation time vary as in
Theorem~\ref{thm:main}. The matrix comparison uses the specified moving real
triangular gauge; its squared-norm consequence concerns ordinary half Aluthge
iteration. The theorem includes arbitrarily slow divergence of the separation
between the two crossover clocks. It gives no quantitative error rate,
dimension-uniform estimate, complex-phase statement, arbitrary upper-triangular
perturbation theorem or result for more than three blocks. Those are separate
directions, not consequences asserted from the diagnostic examples.

\subsection{Research standard, status and verification}
Preparation and assurance reporting follow AIM-R v2.6 Accepted, adopted
22 October 2026 \cite{AIMR}. The principal theorem and its stated consequences
retain candidate status: the established-status threshold has not been met.
The support is a conventional analytical argument using the explicitly stated
candidate foundations in Proposition~\ref{prop:inputs}. The new uniform
bridges, endpoint normalizations, case exhaustion and fixed-prefix limit order
are proved in the text. The earlier source papers remain candidate inputs;
their prior reviews do not become reviews of this extension.

No formal verification is claimed. Finite exact bookkeeping and floating-point
examples are diagnostic support, not a universal proof. The accompanying report
maps the theorem and its dependencies to the written arguments and records the
participating proof-aware checks and the actual review evidence. Draft 1 received
substantive adversarial AI review and a fresh-context exposition audit. The
support records their scope, accepted dependencies, findings and the affected
checks of the clarifications in this revision. No formal or human verification
is inferred from that review. 

\subsection{AI assistance and actual human assessment}
Codex (OpenAI) assisted with formulation, proof development, programming,
literature checks and exposition. Robert Barritz selected the target and scope,
allocated the phases and retains responsibility for release and corrections.
No human mathematical examination of the new result is documented in the
accompanying record. Participating AI construction and self-checks are distinct
from independent review and from human mathematical examination.
Claude (Anthropic) provided two adversarial AI reviews of Draft 1, including
fresh-context exposition assessments. The accompanying report records the examined dependencies,
accepted facts and limitations; it does not claim a full reproof of the
companion papers or human understanding.

\subsection{Tools and computational resources}
\textit{Tool and Computational Resource Disclosure.}
LaTeX produces the article. Python integers and fractions provide optional
finite checks of the clock and product identities. Carried NumPy/SciPy
double-precision diagnostics illustrate particular block sizes and paths;
they do not establish the uniform theorem or a convergence rate. No solver,
accelerator, formal kernel or external AI conversation is required to inspect
the analytical argument. The report gives exact software versions, commands,
arithmetic, control checks and the scopes of carried versus newly run evidence.

\subsection{Reproducibility and supporting material}
The accompanying \texttt{ALUTHGE\_TRANSITION\_SUPPORT\_VERSION\_1.zip},
Version 1 dated 30 October 2026, contains the exact paper and editable sources,
an entry guide \texttt{README.md}, and the \emph{Verification and Reproducibility
Report} at \texttt{report/VERIFICATION\_AND\_REPRODUCIBILITY\_REPORT.md}.
It also provides the claim/dependency map, exact imported proof sources,
optional diagnostics and reproduction instructions. Inspecting the written
proof, checking archive identities and rerunning finite examples are different
routes; none of the latter two certifies the general theorem. The support's
manifest identifies the exact retained files.

\subsection{Reuse and declarations}
Original text, sources and code are offered under CC0 1.0, subject to retained
third-party rights and notices. Imported works keep their own licenses and
attribution.

\subsection{Corrections}
Reports should identify the statement and edition and may be submitted at
\url{https://tally.so/r/XxVr7O}. Robert Barritz retains correction responsibility
under the cited AIM-R process. Released editions will be preserved and
substantive corrections linked to the versions they affect. A substantiated
load-bearing exposition problem is treated as a material report as well as
any mathematical defect it reveals.

\appendix\section{The original bidiagonal cubic model}\label{sec:benchmark}
The original cubic initial matrix is bidiagonal, although a discrete prefix
generally is not. This permits a shorter comparison for that restricted
continuous model and explains the role of logarithmic contraction.
The reference LV contraction is not applied to a general full triangular
prefix: higher diagonals make its first-link equations nonclosed. The proof
retains the whole outer rectangle $X_{13}$ and its mixed grade, and uses full-space ancient
selection and trapping. Nor is the finite-window product drift set to zero.

For the physical cubic flow started directly at the original bidiagonal $N_0$
in the fixed family, the analogous joint late-time comparison follows as follows. Put $T_j^{\rm cut}=\log(1/\delta_j)/\gamma_j$ and
$\tau_b=\frac12\min(T_1^{\rm cut},T_2^{\rm cut})\to\infty$.
Both weights at $\tau_b$ are at most $\sqrt{\delta_j}\to0$.
For this bidiagonal initial model its cut variation stays on the joining unit
entry. Equations \eqref{eq:p2_1}--\eqref{eq:p2_2} therefore show that its cut links at $\tau_b$
are $C_j\delta_j e^{\gamma_j\tau_b}(1+o(1))$, while internal links tend to
their positive $P$ values. The reference with amplitudes $C_j\delta_j$ has
the same relative equivalents by the constant-background bounds. Thus the
log-coordinate difference tends to zero at $\tau_b$.

Both trajectories lie in the box \eqref{eq:p3_2}, so \eqref{eq:p3_3} and the Lipschitz map from
log coordinates to links make their difference uniformly small at every later
time. At observation times tending to infinity before $\tau_b$, the weights
vanish uniformly and the actual disconnected background tends to $P$; both
matrices tend to $P$. This proves the benchmark. It explains the coupled
reference mechanism but cannot replace Sections~\ref{sec:matching}--\ref{sec:uniform} for the discrete prefix.

\end{document}